\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=153mm,textheight=229mm,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The covering numbers C(13,7,6) and C(14,8,7)},
  pdfauthor={Tianying Xie},
  pdfkeywords={covering designs, Witt design, Turan numbers, binary cocycles}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\D}{\mathcal D}
\newcommand{\Q}{\mathcal Q}
\newcommand{\T}{\mathcal T}
\newcommand{\one}{\mathbf 1}
\newcommand{\N}{\mathcal N}
\newcommand{\sets}[2]{\binom{#1}{#2}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\K}{K_7^{(6)}}
\newcommand{\del}[1]{\D_{-#1}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\file}[1]{\texttt{#1}}
\allowdisplaybreaks[1]
\title[The covering numbers \(C(13,7,6)\) and \(C(14,8,7)\)]%
{The covering numbers \(C(13,7,6)\) and \(C(14,8,7)\)}
\author[Tianying Xie]{Tianying Xie\textsuperscript{*}}
\thanks{\textsuperscript{*}School of Mathematics and Statistics, Fuzhou University,
Fuzhou, Fujian 350108, China\hfil\break
\hspace*{\parindent}(\href{mailto:xiety@fzu.edu.cn}{\texttt{xiety@fzu.edu.cn}}).}
\thanks{Research supported by the National Natural Science Foundation of China
under grant No.~12501474.}
\date{}
\begin{document}
\begin{abstract}
We prove that \(C(13,7,6)=264\) and \(C(14,8,7)=471\).
Taking block complements reduces both problems to finding a
smallest family of six-sets such that every seven-set contains
a member of the family.
On thirteen points, every such family of size at most \(267\) contains
a Witt design on twelve points. We characterize the exceptions at
size \(268\), each of which lacks just one block of a Witt design.
We compare overlapping eleven-point restrictions, using exhaustive
search and integer certificates to exclude configurations that
cannot extend. A spectral bound and a count modulo three then show
that a cover on fourteen points has at least \(471\) edges if it
contains \(129\) or more of the \(132\) blocks of a Witt design.
\end{abstract}
\maketitle
\section{Introduction}

A basic problem in design theory asks how many \(k\)-subsets of a
\(v\)-set are needed to cover all its \(t\)-subsets. Write \(C(v,k,t)\)
for this minimum. Counting incidences gives the lower bound
\(\binom vt/\binom kt\), with equality precisely when each \(t\)-set
is covered once. When equality fails, the problem is to determine
how much repeated coverage is unavoidable. One way to approach it
is to ask how much of an exact covering must survive when the
ground set grows.

The small Witt design \(S(5,6,12)\) covers the five-sets of a
twelve-set exactly once with \(132\) blocks. Applegate, Rains and
Sloane~\cite{ARS} found that a \((12,6,5)\)-covering containing no
Witt design needs at least \(137\) blocks. We study the next two
members of the sequence \(C(v,v-6,v-7)\). Taking complements of
individual blocks puts all three problems in the same form. We call
\(\D\subseteq\sets V6\) a \emph{cover} if every seven-set in \(V\)
contains a member of \(\D\), which we call an \emph{edge}. Every
restriction of a cover is again a cover.

Gordon, Kuperberg and Patashnik~\cite{GKP} gave upper bounds of
\(264\) for \(C(13,7,6)\) and \(474\) for \(C(14,8,7)\).
The La Jolla Coverings Repository~\cite{LJ} records a construction
of size \(471\) for the latter parameter dating from 1996~\cite{Lib}.
Applegate, Rains and Sloane~\cite{ARS} proved \(C(13,7,6)\ge257\).
Since each edge survives eight of the fourteen point deletions, this
already gives \(C(14,8,7)\ge\lceil14\cdot257/8\rceil=450\), improving
the lower bound of \(445\) listed in~\cite{Lib}. We prove that the
coverings of sizes \(264\) and \(471\) are optimal.

\begin{theorem}\label{thm:main}
The covering numbers are
\[
          C(13,7,6)=264,\qquad C(14,8,7)=471.
\]
\end{theorem}

Even with the exact value on thirteen points, averaging gives only
\[
    C(14,8,7)\ge\left\lceil\frac{14}{8}\,264\right\rceil=462.
\]
To account for the remaining nine edges, consider a putative cover
with \(470\) edges. Some point deletion has at most
\(\lfloor 8\cdot470/14\rfloor=268\) edges. We therefore need to
understand thirteen-point covers up to four edges above the minimum.

\begin{theorem}\label{thm:stability}
Let \(\D\) be a cover on thirteen points with at most \(268\) edges.
There is a Witt design \(W\) on twelve of the points such that
\(\card{W\setminus\D}\le1\). If \(\D\) contains no Witt design, then
\(|\D|=268\) and \(\D\) arises by the replacement described in
Theorem~\ref{thm:switch}.
\end{theorem}

The replacement removes two edges and inserts six. Thus containment
of the whole design can fail at \(268\) edges. For the extension to
fourteen points we can allow as many as three missing blocks.

\begin{theorem}\label{thm:extension}
If a cover on fourteen points contains at least \(129\) of the \(132\)
blocks of a Witt design on some twelve points, it has at least \(471\)
edges.
\end{theorem}

These covering numbers also determine two Tur\'an numbers. Write
\(\K\) for the complete six-uniform hypergraph on seven vertices.
The edges outside a cover form a \(\K\)-free hypergraph, and conversely.
A \emph{binary cocycle} is a family of six-sets in which every seven-set
contains an even number of edges. Since seven is odd, every such family
is \(\K\)-free. Let \(M_6(v)\) be the maximum size of a binary cocycle
on \(v\) vertices. Kalai~\cite{Kalai} conjectured that for every even
uniformity the cocycle and simplex-free maxima coincide on each finite
vertex set. Our constructions give equality in the following two cases.

\begin{corollary}\label{cor:extreme}
\[
  M_6(13)=\ex(13,\K)=1452,\qquad
  M_6(14)=\ex(14,\K)=2532 .
\]
\end{corollary}

Applegate, Rains and Sloane~\cite{ARS} bounded covering numbers by
extending smaller coverings one point at a time. Here the main
constraint comes from comparing several deletions at once. Their
perfect subfamilies must agree on large intersections. When no such
subfamily is immediately visible, the multiplicities of seven-sets
determine a distinguished point in each of several eleven-point
restrictions. The resulting pairings on twelve points cannot all be
compatible.

After the preliminaries, Section~\ref{sec:links} describes the links
of perfect covers and gives both constructions.
Sections~\ref{sec:eleven} and~\ref{sec:thirteen} force \(129\) blocks
of a Witt design in a thirteen-point cover of size at most \(268\).
This suffices for the fourteen-point bound.
Section~\ref{sec:sharp} sharpens \(129\) to \(131\) and determines
the equality cases in Theorem~\ref{thm:stability}.
Sections~\ref{sec:spectrum} and~\ref{sec:residue} prove
Theorem~\ref{thm:extension} and complete the proof.
Appendices~\ref{app:one}--\ref{app:cert} give the finite searches
and the integer inequalities used in Section~\ref{sec:eleven}.

\section{Preliminaries}\label{sec:pre}
For \(Y\subseteq V\) write \(\D[Y]=\D\cap\sets Y6\). A \emph{deletion}
is the restriction obtained by removing the indicated points from the
ground set. We write \(\del i=\D[V\setminus\{i\}]\) and similarly
\(\del{\{i,j\}}=\D[V\setminus\{i,j\}]\). We abbreviate \(B\cup\{x\}\)
and \(B\setminus\{x\}\) to \(B+x\) and \(B-x\). If \(x\) lies outside
the ground set of a family \(F\), put \(x\ast F=\{S+x:S\in F\}\).

A \emph{face} of a set is a subset obtained by removing one point.
The \emph{multiplicity} of a seven-set is the number of its faces
in \(\D\). A seven-set of multiplicity seven is \emph{saturated}.
For a cover on \(v\) points,
\begin{equation}\label{eq:average}
  (v-6)|\D|\ge\binom v7,\qquad
  \sum_{i\in V}|\del i|=(v-6)|\D|.
\end{equation}
The two counts record, respectively, the seven-sets containing
each edge and the deletions retaining it. Equality in the first
holds precisely when every seven-set has multiplicity one.
We call such a cover \emph{perfect}.

The block complements of a perfect cover form a Steiner system
\(S(v-7,v-6,v)\), in which each \((v-7)\)-set lies in exactly one
block. Write \(W_v\) for a perfect cover on \(v\) points. The sizes
for \(v=8,9,10,11,12\) are \(4,12,30,66,132\), respectively.
Every restriction to at least seven points is perfect. Distinct
edges meet in at most four points, so the \(132\cdot6=\binom{12}5\)
five-faces of \(W_{12}\) are
distinct. Thus \(W_{12}\) itself is a Witt design. Conversely, the same
intersection bound and a count of seven-sets show that every
\(S(5,6,12)\) is perfect.

\begin{lemma}\label{lem:gap}
Two distinct Steiner systems \(S(t,t+1,v)\) on the same point set
differ in at least \(2^t\) blocks in each direction.
\end{lemma}
\begin{proof}
Subtract the second block indicator from the first. Fix a block \(B\)
of weight \(1\). For any proper subset \(I\) of \(B\), the total weight
of blocks containing \(I\) is zero, since both replication numbers are
\(\binom{v-|I|}{t-|I|}/(t+1-|I|)\). Inclusion--exclusion now gives
\((-1)^{t+1-|I|}\) as the total weight of the blocks meeting \(B\)
exactly in \(I\), for every \(I\subseteq B\). Each of the \(2^t\)
positive sums requires a different block of the first system.
Interchanging the systems proves the other bound.
\end{proof}

We apply this lemma to the block complements of perfect covers.
In particular, two different perfect covers on the same nine, ten
or eleven points differ in at least \(4\), \(8\) or \(16\) edges,
respectively, in each direction.

\subsection{Perfect extensions}
For a perfect cover \(W\) on \(X\), write
\(\N(W)=\sets X6\setminus W\) for its nonblocks.
In an extension by \(a\), the link is the family of five-sets \(S\)
with \(S+a\) an edge. A perfect extension requires the six-element
supersets of the chosen five-sets to partition \(\N(W)\).
In particular, no chosen five-set is a face of a block.
For two new points \(a,b\), their separate perfect links must be
disjoint. To complete them, choose four-sets \(R\) for the edges
\(R+a+b\). Their five-element supersets must partition the five-sets
outside the two links. These conditions are sufficient by separating
seven-sets according to the number of new points they contain.

\begin{lemma}\label{lem:tower}
Each \(W_v\), \(8\le v\le12\), is unique up to isomorphism.
For a fixed \(W_v\) the numbers of perfect one-point links are
\[
\begin{array}{c|rrrr}
v&8&9&10&11\\ \hline
\text{number of links}&8&3&2&1\\
\text{size of a link}&8&18&36&66
\end{array}
\]
For \(v=9,10\) distinct links are disjoint. For \(v=8,9,10\) every
disjoint pair has exactly one perfect two-point completion.
The automorphism group of \(W_{11}\) is transitive on triples
and on blocks.
\end{lemma}
\begin{proof}
On eight points the complementary pairs form a perfect matching,
which we may take to be \(01,23,45,67\).
To extend the system, use one column for each
eligible face, consisting of all its supersets of the required size.
Choose the first uncovered set and try every column containing it
that is disjoint from the sets already covered. In a partition exactly
one such column covers that set. Repeating the step therefore lists
all partitions, giving the numbers in the table. The same search on
the five-sets outside each disjoint pair of links gives a unique
completion in the stated cases.

To check uniqueness up to isomorphism, start with the \(4!\,2^4\)
symmetries of the matching. At each step the images of the first
link under the retained permutations exhaust the list of links.
Keep the permutations preserving this link and extend them by
fixing the new point. This proves uniqueness by induction.

For the last assertion fix the triple of points added to \(W_8\)
to obtain \(W_{11}\). Map them, in order, to the points of a target
triple in increasing order. The complementary eight-sets each carry
a matching, so there are \(4!\,2^4\) matching isomorphisms to try.
For each of the \(\binom{11}3=165\) targets, at least one of the
resulting permutations preserves all \(66\) blocks. Starting with
one block and repeatedly applying these verified permutations
gives all \(66\) blocks.
\end{proof}

In particular, let \(A,B\) be the two perfect links on \(W_{10}\),
let \(C\) be the remaining \(180\) five-sets, and let \(\Q\) be the
Steiner quadruple system formed by complementing the edges of \(W_{10}\).
For a four-set \(R\) the numbers of its extensions in \(A,B,C\) are
\begin{equation}\label{eq:quad}
       (0,0,6)\quad(R\in\Q),\qquad
       (1,1,4)\quad(R\notin\Q).
\end{equation}
Indeed, listing the six five-sets above each of the \(\binom{10}4\)
four-sets in the model of Lemma~\ref{lem:tower} gives these two
patterns. No two members of \(\Q\) share a triple. Their five-element
supersets are therefore distinct, and the \(30\cdot6=180\) such
supersets partition \(C\).

\subsection{Two elementary obstructions}
Fix a perfect cover \(W\) and compare it with another cover on the
same \(v\) points. Each missing block \(B\) of \(W\) leaves \(v-6\)
seven-sets \(B+x\) to be covered by edges outside \(W\). We call
these seven-sets \emph{demands} and choose one \emph{witness} edge
for each. The witnesses for \(B\) are distinct, since two extensions
of \(B\) intersect in \(B\) itself. For two missing blocks the lists
of witnesses overlap in at most two entries. Indeed, a common witness
differs from each block in one point. Hence the blocks meet in four
points, and the point added to the first block must be one of the
two points in the second block outside the first.

\begin{lemma}\label{lem:repeat}
A cover on eleven points containing \(W_9\) and two copies of the same
perfect link \(F\) at different new points has at least \(74\) edges.
\end{lemma}
\begin{proof}
The prescribed edges number \(12+2\cdot18=48\).
Let \(s\) further edges use exactly one new point, with multiplicity
\(f(S)\) over the old five-sets \(S\). Let \(G\) be the four-sets joined
to both points. Put
\[
 q(S)=|G\cap\sets S4|+f(S)-\one_{S\notin F}\ge0 .
\]
This is nonnegative because the seven-set obtained by adjoining
both new points to \(S\) must be covered.
For each of the \(72\) nonblocks \(Y\) of \(W_9\), exactly one face
is in \(F\). Hence
\[
 \sum_{S\in\binom Y5}q(S)=2|G\cap\sets Y4|-5+\sum_{S\in\binom Y5} f(S).
\]
Each additional edge counted by \(s\) affects at most four sums.
Hence at least \(72-4s\) sums are odd and therefore positive.
Each \(q(S)\) occurs at most four times. Thus
\(4(5|G|+s-108)\ge72-4s\), giving \(5|G|+2s\ge126\).
It follows that \(|G|+s\ge26\), as required.
\end{proof}

Call a family of six-sets \emph{even} if every seven-set contains
an even number of its members.
\begin{lemma}\label{lem:star}
On \(v=11\) or \(12\) points a nonempty even family has at least
\(v-5\) edges. If it has fewer than \(2(v-6)\), it consists of all
six-sets containing a fixed five-set.
\end{lemma}
\begin{proof}
Each edge and one witness in each of its seven-element extensions
give \(v-5\) distinct edges. If two edges meet in at most four points,
their two lists, including the edges themselves, overlap in at most
two places by the preceding observation. Thus every two edges meet
in five points under the strict size bound.
Fix \(S+i,S+j\). Every other edge contains \(S\) or lies inside
\(S+i+j\). An edge containing \(S\) and leaving this seven-set
cannot coexist with one inside it that misses part of \(S\).
Confinement to one seven-set violates parity upon extending an
edge by an outside point. Thus every edge contains \(S\), and
parity forces all extensions of \(S\).
\end{proof}

\section{Exact links of perfect covers}\label{sec:links}
A perfect one-point extension of \(W_{12}\) is impossible, since
every five-set is already a face of a block. To construct a small
extension we allow repeated coverage over blocks and keep the
partition condition over nonblocks.

A family \(F\subseteq\sets X5\) is an \emph{exact link} of \(W\) on
\(X\) if each member of \(\N(W)\) has exactly one face in \(F\).
For \(B\in W\) mark \(i\in B\) when \(B-i\in F\). We call \(B\)
\emph{full} if all six points are marked. On adjoining a point \(x\)
with link \(F\), the multiplicity of \(B+x\) is one plus the number
of marks on \(B\). In particular, full blocks give saturated seven-sets.

\begin{proposition}\label{prop:links}
For a fixed \(W_{11}\) the exact links consist of its perfect link
of size \(66\) and twelve links of size \(77\). For a fixed \(W_{12}\)
there are twelve exact links, all of size \(132\).
In both cases each block has either zero or six marks.
For \(W_{12}\) each link consists of the faces of \(22\) full blocks,
of which eleven avoid any specified point. Distinct links on \(W_{12}\)
share exactly twelve five-sets.
\end{proposition}

\begin{proof}
Fix \(B\in W\) and \(x\in X\setminus B\). Each of the six nonblocks
\(B-i+x\) must have one chosen face. A face \(B-\{i,j\}+x\)
accounts for both \(i\) and \(j\). Thus the pairs giving such faces
form a perfect matching of the unmarked points of \(B\).
Any pair can be used by at most two outside points. Otherwise
the unions of the corresponding chosen faces, taken two at a time,
would have to be blocks, and two of those blocks would share five
points. The number of marks is even, and four marks would force
the only available pair to be used at least five times.

Suppose that the marked set is a pair \(M\). There are three matchings
of \(B\setminus M\). Their frequencies are \(2,2,1\) on eleven
points and \(2,2,2\) on twelve. When a matching \(\{I,J\}\) is used
twice, say at the pair \(Y\) of outside points, both
\[
                 (B\setminus I)\cup Y,\qquad (B\setminus J)\cup Y
\]
are blocks with both points of \(Y\) marked. We describe the finite
test for these possible repetitions. For every state \((B,M)\) and
each matching, list all pairs \(Y\subset X\setminus B\) for which
both displayed sets are blocks. Each list has size at most one.
Precisely two lists are nonempty on eleven points, and all three
are nonempty on twelve. The specified pairs are disjoint, so they
also determine the remaining matching on eleven points. Denote by
\(H(B,M)\) the \(2(|X|-6)\) chosen faces forced by these matchings.

The two blocks arising from a repeated matching meet in \(M\cup Y\).
If both were full, their intersection together with one new point
from each block would be a nonblock with two chosen faces.
Consequently at least one of them has marked set exactly \(Y\).
Choose two repeated matchings. For each we try both possibilities
for a block with marked set \(Y\). In all four combinations the two forced
families \(H\) are disjoint, yet their sets of nonblock supersets
intersect in exactly two nonblocks. Each of these nonblocks would
have two distinct chosen faces, a contradiction. The counts are
\[
\begin{array}{c|rrr}
 |X| & \text{states} & \text{pairs of repetitions per state}
     & \text{choices checked}\\ \hline
 11&990&1&3960\\
 12&1980&3&23760
\end{array}
\]

It remains to partition the nonblocks. For each five-set in no block
take the column of its nonblock supersets. For each block take a
single column containing the nonblock supersets of its six faces.
Within the latter column there is no repetition, since the union of
two faces is the block itself. Different blocks do not share a face.
The partition recursion of Lemma~\ref{lem:tower} gives the stated
numbers and sizes. On twelve points every five-set lies in a
unique block, so each exact link consists of the faces of
\(132/6=22\) full blocks. Counting those avoiding each point and
intersecting all \(\binom{12}2\) pairs of links gives the remaining
assertions.
\end{proof}

\subsection{The constructions}
The classification gives a short way to reconstruct both upper bounds.
Fix \(W=W_{12}\) on \(X\). For an exact link \(F\),
\[
                    W\cup(x\ast F)
\]
is a cover of size \(264\). Its \(22\) full blocks give saturated
seven-sets through \(x\). The other \(1694\) seven-sets have
multiplicity one.

For the second construction take any two distinct exact links \(F,H\).
Define
\begin{align*}
 P&=\bigcup_{S\in F\cap H}\binom S4,\\
 \mathcal R&=\{S\in\sets X5\setminus(F\cup H):\ \sets S4\cap P=\varnothing\},\\
 A&=\{R\in\sets X4:\ \text{every five-set containing }R
                         \text{ belongs to }\mathcal R\}.
\end{align*}
For each of the \(\binom{12}2=66\) pairs, list the four-faces of
the common five-sets and then test the eight supersets of each
four-set. In every case \(|P|=30\), \(|\mathcal R|=360\) and
\(|A|=45\). Each member of \(\mathcal R\) contains exactly one
member of \(A\).
Thus the family
\begin{equation}\label{eq:construction}
 W\ \cup\ (x\ast F)\ \cup\ (y\ast H)\
       \cup\ \{R+x+y:R\in P\cup A\}
\end{equation}
has \(132+2\cdot132+30+45=471\) edges. After the two links are
added, only the sets \(S+x+y\) with \(S\notin F\cup H\) remain to
be covered. If \(S\) contains no member of \(P\), it belongs to
\(\mathcal R\) and contains a member of \(A\). Counting the selected
faces of all \(\binom{14}7\) seven-sets gives \(3376\) of multiplicity
one and \(56\) of multiplicity seven for every pair. Complementing
the blocks of the recorded covering~\cite{LJ,Lib} gives the same
distribution by a separate count.

\subsection{Small restrictions of exact links}
We shall need to recognize a link from its restrictions and to
decide when several such restrictions can occur in a single cover.
The following two types describe the configurations that survive
these tests.
Call an eleven-point cover of size \(72\) a cover of \emph{type \(T\)}
with centre \(a\) if deleting \(a\) leaves \(W_{10}\), all saturated
seven-sets contain \(a\), and every other seven-set has multiplicity
one. There are exactly five saturated seven-sets, by counting incidences.
A cover of \emph{type \(P\)} on twelve points is \(W_{11}\cup(a\ast F)\)
for a \(77\)-element exact link \(F\). Its centre is \(a\).

\begin{lemma}\label{lem:restrictions}
Deleting any old point of a cover of type \(P\) gives type \(T\)
with the same centre. For any prescribed old deletion, restriction
is a bijection from the twelve links of size \(77\) to the possible
links of type \(T\) over the resulting \(W_{10}\). Two distinct
links of size \(77\) remain distinct on every nine old points.
In type \(T\) the saturated seven-sets intersect in the centre alone.
Deleting any other point leaves \(33\) edges and two saturated seven-sets.
\end{lemma}
\begin{proof}
A link of type \(T\) is exact on the nonblocks, and contributes
zero or six faces to each block. Conversely these conditions and
link size \(42\) suffice. Apply the grouped column search of
Proposition~\ref{prop:links} to each ten-point restriction of \(W_{11}\).
It gives two links of size \(36\) and twelve of size \(42\).
The latter are precisely the twelve distinct restrictions of the
\(77\)-element links. For each old point record which of the five
saturated sets contain it. In each cover the ten records are exactly
the ten triples of these five sets. Thus each old point lies in
three saturated sets and misses two, and only the centre lies in
all five. Deleting an old point leaves
\((\binom{10}7+2\cdot6)/4=33\) edges. Finally, on every nine-set
of old points each restricted link has size \(21\), and two
different links have restrictions meeting in \(1\) or \(6\) members.
\end{proof}

\begin{lemma}\label{lem:twoP}
A cover on thirteen points with at most \(268\) edges cannot contain
two covers of type \(P\) on the same \(W_{11}\) with different new points.
\end{lemma}
\begin{proof}
Write \(F,H\) for the two links. There are at most
\(268-66-2\cdot77=48\) further edges to cover the five-sets outside
\(F\cup H\) joined to both new points. If \(F=H\), the \(385\) demands
exceed \(48\cdot7\).
For each distinct pair the intersection has size seven and includes
a face of a block of \(W_{11}\). Of the \(315\) demands, give weight
three to those containing a four-set whose seven supersets are all
demands, and weight four to the others.
For each of the \(66\) pairs, exactly \(30\) such four-sets account for
\(210\) demands. Among all \(330\) four-sets, five have total demand
weight \(24\), and all others have weight at most \(21\).
These counts are obtained by listing the seven extensions of each
four-set. An additional edge using at most one new point contributes
at most four. Thus \(48\) edges contribute at most
\(48\cdot21+5\cdot3=1023<1050=210\cdot3+105\cdot4\).
\end{proof}

\begin{lemma}\label{lem:triangle}
Fix \(W_{10}\) and three extensions of type \(T\), each centred at
a different new point. For at least one pair there is no cover of
size at most \(144\) on the corresponding twelve points whose two
restrictions are the prescribed extensions.
\end{lemma}
\begin{proof}
For each of the twelve links let \(P_i\) be its five full blocks.
For a pair at most \(144-30-2\cdot42=30\) four-sets can be joined
to both points. Each covers at most six of the five-sets outside the
two links. Equal links leave \(210\) demands. For distinct intersecting
\(P_i,P_j\), their intersection has size one and there are \(174\)
demands. At least \(24\) of the \(30\) columns would have to cover
six demands each, since \(23\cdot6+7\cdot5<174\). All \(27\)
columns of size six together cover only \(138\) demands, leaving
\(36\) for at most six smaller columns of size at most five.
Thus the three \(P_i\) would have to be pairwise disjoint.
The disjointness graph of the \(P_i\) is
\(K_{6,6}\). To check this, put the six sets meeting \(P_1\) on one
side and compare each pair across and within the two sides.
All counts use only the twelve links in Lemma~\ref{lem:restrictions}.
The graph has no triangle.
\end{proof}

\section{Covers on eleven points}\label{sec:eleven}
Call an eleven-point cover \emph{small} if it has at most \(71\)
edges. We first show that every small cover contains at least
\(65\) blocks of a perfect cover. The argument changes at \(72\)
edges. There we use the two outside points of the ambient
thirteen-point cover to rule out local configurations.

\begin{lemma}\label{lem:ten}
A cover on ten points with at most \(32\) edges contains a \(W_{10}\).
\end{lemma}
\begin{proof}
By \eqref{eq:average} some nine-point deletion has at most
\(\lfloor4\cdot32/10\rfloor=12\) edges and hence is perfect.
The new link covers the \(72\) nonblocks of \(W_9\).
It has at most \(32-12=20\) members. In Appendix~\ref{app:enum}
we enumerate partial covers of these \(72\) rows by five-sets with
a budget of \(21\), allowing overlaps. Every cover within budget
contains an output, and all outputs without a perfect link have
size \(21\). Hence our link contains a perfect link.
\end{proof}

\begin{lemma}\label{lem:small}
A small cover of size \(66+d\) contains all but at most one edge of
a \(W_{11}\). If a block is missing, then \(d\ge4\).
\end{lemma}
\begin{proof}
The total excess of the ten-point deletions over \(30\) is
\(5d\le25\). At least three deletions have size at most \(32\).
Mark three corresponding points. By Lemma~\ref{lem:ten}, each
of their deletions contains a perfect cover, which we call its
\emph{model}. Two models agree on their nine common points.
Otherwise Lemma~\ref{lem:gap} would force at least four extra
edges in one of the deletions, which has room for only two.
Their links on these nine points are distinct by Lemma~\ref{lem:repeat}
and so complete uniquely to a \(W_{11}\) by Lemma~\ref{lem:tower}.
The third model agrees with this completion on two nine-sets.
These intersect in eight points, so uniqueness of the two-point
completion over \(W_8\) gives agreement on all ten points.

Any missing block of this \(W_{11}\) contains all three marked points.
Removing them from the blocks through the marked triple gives a
family \(P\) of eight triples on the remaining eight points. Any two
meet in at most one point. If \(r\) blocks are missing, the \(5r\)
demands correspond to the four-sets containing one of the missing
triples. An extra edge through all three marked points projects to
a triple outside \(P\).
An extra edge missing a marked point can meet at most one demand.
If it meets one, replace it by any face outside \(P\) of the corresponding
four-set. Hence \(r+d\) triples outside \(P\) suffice.

By Lemma~\ref{lem:tower} we may fix the marked triple. For each
\(r\ge2\), the minimum number of triples outside \(P\) needed to
cover the demands, minimized over the \(r\) missing triples, is
\[
\begin{array}{c|rrrrrrr}
 r&2&3&4&5&6&7&8\\ \hline
 \text{minimum}&8&9&11&12&12&15&16
\end{array}
\]
To obtain the table, consider each of the \(2^8-1-8=247\) possible
missing subfamilies. The first uncovered four-set has exactly three
faces outside \(P\). Try each face, remove the demands it covers,
and add one to the least of the three remaining costs. The empty
family of demands has cost zero. Every entry exceeds \(r+5\),
whereas at most \(r+d\le r+5\) triples are available.
One missing block needs five distinct extra edges, giving \(d\ge4\).
\end{proof}

\subsection{The case of 72 edges}
For the rest of this section and Section~\ref{sec:thirteen}, assume that
\begin{equation}\label{eq:hyp}
 \begin{gathered}
 \D\text{ is a cover on thirteen points with }|\D|\le268,\\
 |W\cap\D|\le128\text{ for every Witt design }W
      \text{ on any twelve of the points}.
 \end{gathered}
\end{equation}
We will derive a contradiction by comparing the restrictions of
\(\D\) to twelve points. For that comparison we first need the
following classification on eleven points.

\begin{proposition}\label{prop:72}
Under \eqref{eq:hyp}, every eleven-point restriction of size \(72\)
is of type \(T\).
\end{proposition}

\begin{proof}
Let \(U=\D[X]\) have \(72\) edges, and let \(x,y\) be the two points
outside \(X\). We split the proof according to the maximum of
\(|U\cap W|\) over all perfect covers \(W\) on \(X\).

\smallskip\noindent
\emph{A complete model.}
Suppose \(U=W\cup E\) with \(W=W_{11}\) and \(|E|=6\).
Let \(F\) and \(F'\) denote the links at \(x\) and \(y\) on \(X\),
and let \(G\) consist of the four-sets joined to both.
Thus \(|F|+|F'|+|G|=|\D|-72\).
The \(396\) faces of \(W\) form a family \(C\) whose complement
among the five-sets is the perfect link \(M\). Each four-set belongs
to three blocks of \(W\), hence to six members of \(C\).
Indeed it belongs to four Witt blocks in the perfect twelve-point
extension, one through the new point.

Let \(m_F(Y)=|F\cap\sets Y5|\) and \(c_F=|F\cap C|\). Define
\begin{align}
 h(F)&=\sum_{Y\in\N(W)}(m_F(Y)-\one_{Y\notin E})
          =6|F|-c_F-390\ge0,\label{eq:slack11}\\
 L&=6|G|+c_F+c_{F'}-396\ge0.\notag
\end{align}
Indeed, each of the \(396-6=390\) nonblocks outside \(E\) needs
an \(F\)-face, and each five-set lies in six nonblocks, or five
if it belongs to \(C\). Each \(S\in C\) gives a demand \(S+x+y\),
which is met by a link containing \(S\) or by a four-face of \(S\)
in \(G\). Thus both lines sum nonnegative individual slacks.
The identity \(h(F)+h(F')+L=6(|\D|-268)\) forces
equality throughout. In particular the only nonblocks without an
\(F\)-face are the members of \(E\), the others have one each, and
\(F\cap F'\cap C=\varnothing\).

Let \(Z\) consist of six-sets \(Y\) for which \(m_F(Y)\) and
\(\one_{Y\notin W}\) have different parity. This is an even family,
since each five-face is counted twice in a seven-set and each
seven-set has six nonblocks. Moreover \(Z\setminus W=E\). Two blocks
in \(Z\) would require at least \(2\cdot5-2=8\) different nonblocks
in \(Z\), by the witness argument preceding Lemma~\ref{lem:repeat}.
Hence \(|Z|\le7\). By Lemma~\ref{lem:star}, \(Z\) is a star of
size six, so \(Z=E\). Its common five-set \(p\) lies in no block
of \(W\), hence belongs to \(M\). It cannot lie in \(F\), since
the members of \(E\) have no \(F\)-face. The same argument for
\(F'\) gives the same \(p\), as \(E\) determines its centre.
Adjoining \(p\) to both links makes them exact. Two links of size
\(77\), even if equal, share a member of \(C\) by the pair count
in the proof of Lemma~\ref{lem:twoP}. Since \(F\cap F'\cap C\)
is empty, at least one enlarged link must be \(M\).
The corresponding twelve points already contain \(66+65=131\)
Witt blocks, contrary to \eqref{eq:hyp}.

\smallskip\noindent
\emph{One missing block.}
If \(U\) contains exactly \(65\) blocks of some \(W_{11}\), there
are seven extra edges. The total slack increases by two.
Lemma~\ref{lem:one} in Appendix~\ref{app:one} excludes this case
by a parity argument followed by an exact cover search.

\smallskip\noindent
\emph{At least two missing blocks in every model.}
The ten-point deletions of \(U\) have total size \(5\cdot72=360\).
At least one has size at most \(32\), so it contains a perfect model
by Lemma~\ref{lem:ten}. If only one deletion contains a perfect model,
the lower bounds \(30\) for that deletion and \(33\) for each of the
others must all be attained, since
\(30+10\cdot33=360\). The search in Appendix~\ref{app:enum} leaves a cover
of type \(T\) and two cases excluded by the extension inequalities
in Appendix~\ref{app:cert}.

Otherwise choose a deletion of size at most \(32\) and one other
deletion containing a perfect model. Their models agree on the
common nine points by Lemma~\ref{lem:gap} and give different links
by Lemma~\ref{lem:repeat}. Complete them to \(W_{11}\).
The missing blocks all contain the two extension points, and there
are at least two missing blocks by the preceding exclusions.
Appendices~\ref{app:enum} and~\ref{app:cert} reduce this case to
\(33\) further integer inequalities and exclude it.
\end{proof}

\section{Forcing 129 blocks of a Witt design}\label{sec:thirteen}
Under \eqref{eq:hyp}, a twelve-point restriction with at most \(144\)
edges has average deletion size at most \(72\). We first show that
at most one deletion can have fewer than \(72\) edges.
Consequently, many of the other deletions have exactly \(72\)
edges, and Proposition~\ref{prop:72} determines their structure.
All deletions of a restriction are taken within its own ground set.

\begin{lemma}\label{lem:atmostone}
A twelve-point restriction with at most \(144\) edges has at most
one small deletion.
\end{lemma}
\begin{proof}
Let \(U\) have \(132+k\le144\) edges and suppose its deletions at
\(a,b\) are small. Take the perfect models given by Lemma~\ref{lem:small}.
Each deletion lacks at most one model edge and has at most six extra
edges. On the ten common points, an edge of the first model outside
the second is either missing from the first deletion or extra in
the second. The one-sided difference is therefore at most seven.
Lemma~\ref{lem:gap} forces agreement. We compare the two links of
this common \(W_{10}\).

\smallskip\noindent
\emph{The two links coincide.}
The prescribed models together have \(30+2\cdot36=102\) edges.
Let \(s\le2\) be the number missing, and \(b_i\) the number of extra
edges containing \(i\) of \(a,b\). In \eqref{eq:quad} take \(A\) to
be the repeated link. Give the five-sets of \(C\) weight one and
those of \(B\) weight two. They all need covering upon adding both
points, with total weight \(180+72=252\). By \eqref{eq:quad} every
four-set accounts for weight six. Consequently
\[
 6b_2+2b_1\ge252,\qquad
 |U|\ge144-s+b_0+\tfrac23 b_1 .
\]
If \(s>0\), one small deletion must repair a block with five distinct
extra edges, so \(b_0+b_1\ge5\), impossible. Otherwise \(b_0=b_1=0\).
Deleting any old point leaves two repeated perfect extensions of a
common \(W_9\), so Lemma~\ref{lem:repeat} gives
\(6|U|\ge2\cdot66+10\cdot74>6\cdot144\).

\smallskip\noindent
\emph{The links differ.}
Complete to \(W=W_{12}\). Write \(r=|W\setminus U|\), and let \(s\le2\)
count the missing blocks not containing both \(a,b\). There are \(k+r\)
extra edges. The \(r-s\) missing blocks containing both points leave
\(6(r-s)\) distinct demands. An extra edge through both points meets
at most four of them. Indeed its old four-set is outside \(\Q\),
and each of its four triples determines just one member of \(\Q\).
An extra edge missing at least one of \(a,b\) meets at most one
demand. If \(s>0\), at least five extra edges are of this latter kind.
Thus
\begin{equation}\label{eq:missing}
 6(r-s)\le4(k+r)-15\one_{s>0},\qquad r\le2k .
\end{equation}
Of the \(792\) nonblocks of \(W\), exactly \(k+r\) are edges of
\(U\). On adjoining the thirteenth point, each five-set in its
link covers six nonblocks, so
\[
  268\ge132+k+(792-k-r)/6,\qquad r\ge5k-24.
\]
Combining \(r\ge5k-24\) with \(r\le2k\) from \eqref{eq:missing}
gives \(k\le8\).
The sum of the twelve excesses over \(66\)
is \(6k\), so there are at least \(12-k\) small deletions. For any
third small deletion its model agrees with each of the first two
on the respective ten-point overlap by the same difference bound.
Uniqueness of completion over nine points makes it the restriction
of \(W\). Each small deletion thus misses at most one block of \(W\).

If \(k=8\), choose four small deletions. Apart from at most four
exceptions, the missing blocks contain all four marked points.
A four-set lies in four Witt blocks, giving \(r\le8\), whereas
\(r\ge5k-24=16\). For \(k=7\) the five marked points lie in one
Witt block, so \(r\le5+1<11\).
If \(k=6\), then \(r\ge6\). At most three points belong to every
missing block, so at least nine deletions have a missing block.
Each has excess at least four by Lemma~\ref{lem:small} if it is small,
or at least six if it is not small. The total excess \(36\) is
already required by nine deletions of excess four. Thus every
deletion is small and each misses at most one model block. This
would give \(6r\le12\), a contradiction. Finally, for \(k\le5\),
two missing blocks would be visible in at least eight deletions,
since they meet in at most four points. This gives \(6k\ge32\),
again impossible. Hence \(r\le1\), contrary to \eqref{eq:hyp}.
\end{proof}

\begin{lemma}\label{lem:types}
Every twelve-point restriction of size at most \(144\) has size
\(143\) or \(144\) and has one of the following forms.
\begin{enumerate}
\item[\rm (I)] All deletions are of type \(T\). The centres define
a perfect matching of the twelve points, pairing a deleted point
with the centre of the resulting cover.
\item[\rm (\(P^+\))] The restriction consists of a cover of type
\(P\) and at most one further edge. Its centre is the unique point
whose deletion leaves at most \(67\) edges.
\end{enumerate}
\end{lemma}
\begin{proof}
Lemma~\ref{lem:atmostone} gives the lower bound
\((66+11\cdot72)/6=143\). If there is no small deletion, all twelve
deletions have size \(72\) and are of type \(T\) by
Proposition~\ref{prop:72}. By Lemma~\ref{lem:restrictions}, the
centre is the unique point whose further deletion leaves \(30\)
edges. This criterion is symmetric in the two deleted points,
so it defines a perfect matching.

Suppose the unique small deletion, at \(a\), has size \(66+d\).
The other eleven deletions have total excess over \(72\) at most
\(6-d\). Mark the points at which deletion gives type \(T\).
There are at least \(5+d\) marks. For each such deletion the centre
must be \(a\). Otherwise the small deletion contains two saturated
seven-sets by Lemma~\ref{lem:restrictions}. Together they have at least
\(13\) distinct faces, of which its perfect model supplies at most
two and the extra edges at most six.

Deleting any marked point from the small deletion gives a perfect
ten-point system. This coincides with the restriction of its model
by Lemma~\ref{lem:gap}. Every missing model edge would have to
contain all the marks. But a missing edge implies \(d\ge4\), giving
at least nine marks, too many for a six-set. Every extra edge also
contains all the marks. If \(d\ge2\) there would be at least seven
marks, so \(d\le1\).

Use this \(W_{11}\) as the base. By Lemma~\ref{lem:restrictions}
each marked deletion prescribes a unique \(77\)-element link, and
these prescriptions agree since they agree on the common nine old
points. A discrepancy with the actual link must contain all marks.
With at least six marks there is none. With five marks \(d=0\),
the link has size at least \(143-66=77\), and only the five-set of
marks can differ. Hence the restriction contains a cover of type
\(P\) with at most one extra edge.
\end{proof}

\begin{proposition}\label{prop:129}
Every thirteen-point cover with at most \(268\) edges contains at
least \(129\) blocks of a Witt design on some twelve points.
\end{proposition}
\begin{proof}
Continue under \eqref{eq:hyp}, indexing each twelve-point restriction
by its deleted point. Let \(p\) count the restrictions of size \(143\)
and \(q\) those of size at most \(144\). Then
\[
       13\cdot145-q-p\le7|\D|\le1876,
       \qquad q\ge\max\{p,9-p\}\ge5 .
\]

First compare two indices \(i,j\) of type \(P^+\). If \(j\) is
the centre at \(i\), the common deletion \(\del{\{i,j\}}\) has at most
\(67\) edges. Hence \(i\) is also the centre at \(j\).
The two perfect models on this eleven-set differ in at most one
edge in each direction, so Lemma~\ref{lem:gap} makes them identical.
Lemma~\ref{lem:twoP} rules out the resulting pair of extensions.

Otherwise the common deletion is of type \(T\) with at most one
extra edge in either description. Adding one edge cannot saturate
a seven-set of multiplicity one. The five saturated sets therefore
remain unchanged, and their intersection determines the same centre
in both descriptions.

Suppose there are \(m>0\) indices of type I and \(b\) of type \(P^+\).
The centre of a \(P^+\) restriction cannot be a type I index, since
the common deletion would have both at most \(67\) and exactly \(72\)
edges. For a type I index \(i\), its matching must pair each \(P^+\)
index with the latter's centre, as seen in their common deletion.
Since all \(P^+\) indices have the same centre when there are two
or more, we obtain \(b\le1\).
Moreover two other type I indices \(j,k\) cannot form a pair in
the matching at \(i\). Otherwise deleting \(i,j,k\) gives a perfect
ten-point system. Adding back any one of the three points gives
type \(T\) centred at that point. These three extensions are pairwise
compatible, contradicting Lemma~\ref{lem:triangle}. Since only
\(P^+\) restrictions can have size \(143\), we have \(p\le b\).
In the matching at \(i\), each of the other \(m-1\) type I indices
must be paired outside both types. Thus
\[
             m\ge9-2b,\qquad m-1\le13-m-b,
\]
which are incompatible for \(b=0,1\).

There remain at least five indices of type \(P^+\) with common
centre \(a\). Mark these indices. In \(\del a\), deletion of any
marked point leaves
a perfect eleven-point system with at most one extra edge.
The models agree on pairwise overlaps by Lemma~\ref{lem:gap}.
Two cannot repeat the same extension of their ten-point overlap.
Indeed, after deleting a third marked point, a repeated link
would still give \(18\) disjoint pairs of edges, each pair lying
in a seven-set. A perfect model could contain at most one edge
of each pair, leaving at least \(18\) extra edges where only one
is allowed. Thus two models complete to a \(W_{12}\), and every
other marked model agrees with it by unique completion over nine
points. A missing block must contain every marked point. Since
five points determine a unique Witt block, at most one block can
be missing, contrary to \eqref{eq:hyp}.
\end{proof}

\section{The sharp threshold on thirteen points}\label{sec:sharp}

Proposition~\ref{prop:129} leaves at most three missing Witt blocks.
Counting their witnesses will rule out two or three. To understand
a single missing block, we need to recognize an exact link after a
small change. Throughout this section \(W=W_{12}\) on \(X\).
A family \(F\subseteq\sets X5\) \emph{misses} a nonblock if none
of its faces belong to \(F\).

\begin{lemma}\label{lem:near}
Suppose \(|F|=132+a\) and \(F\) misses \(s\) nonblocks.
\begin{enumerate}
\item If \(a=0\) and \(s\le4\), then \(F\) is exact.
\item If \(a=-1\) and \(s\le7\), then \(s=6\), and adding one
five-set makes \(F\) exact.
\item If \(a=1\) and \(s\le1\), then deleting one five-set makes
\(F\) exact.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(P\) be the nonblocks with even \(F\)-multiplicity and \(O\)
the blocks with an odd number of marks. The family \(P\cup O\)
is even, as in the proof of Proposition~\ref{prop:72}.
Each five-set belongs to one block and six nonblocks. On the
nonblocks the total positive deviation from multiplicity one is
\(6a+s\), and the total negative deviation is \(s\). Every member
of \(P\) contributes at least one to the sum of the absolute
deviations. Also, the total number of marks is \(|F|\). Thus
\[
             |P|\le6a+2s,\qquad |O|\equiv a\pmod 2 .
\]
Two members of \(O\) would require at least \(12-2=10\) members
of \(P\), by applying parity to their seven-element extensions.
In all three cases \(|P|\le8\), so \(|O|\le1\).

If \(a=0\) then \(O\) is empty. A nonempty \(P\) would be a full
star by Lemma~\ref{lem:star}, which includes a block of \(W\).
Thus \(P\) is empty and all multiplicities are one by their sum.
For \(a=\pm1\), there is one odd block \(B\), and \(P\cup O\)
is a star with centre \(e=B-i\). All missed nonblocks must be among
its six nonblocks. When \(a=-1\), counting gives \(s\ge6\).
Thus all six are missed, all others have multiplicity one, and
adding \(e\) suffices.

Let \(a=1\). If \(e\in F\), the six nonblocks of the star have
multiplicity at least two, and no nonblock is missed. These six
repetitions use the entire excess, so remove \(e\).
Suppose \(e\notin F\). At least five of the six nonblocks \(e+x\),
\(x\in X\setminus B\), require at least two chosen faces \(e-j+x\)
each. After these repetitions at most two units of excess remain.
Outside the star, nonblock multiplicities are odd, so at most one
such nonblock is repeated.

For fixed \(j\in e\) at most two distinct \(x\) can be used.
Three choices would give three unions \(e-j+x+y\), at most one
a block, since the pairs completing a given four-set to a block
form a matching. Thus at most ten faces are available. Equality is
forced, with \(s=1\) and two choices of \(x\) for every \(j\).
Since \(B\) has an odd number of marks and \(e\notin F\), some
\(B-j\) with \(j\in e\) belongs to \(F\). The corresponding two
points \(x\) now yield two repeated nonblocks \(B-j+x\) outside
the star, a contradiction.
\end{proof}

\begin{theorem}\label{thm:switch}
The minimum size of a thirteen-point cover containing no Witt design
is \(268\). The covers attaining this minimum are precisely the
following. Start with \(W\cup(x\ast F^*)\), where \(F^*\) is an exact
link of \(W\). Choose a full block \(B\) and a face \(e\) of \(B\).
Replace
\[
             B,\ e+x\qquad\text{by}\qquad
             \{e+y:y\in X\setminus B\}.
\]
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:stability} and~\ref{thm:switch}]
Let \(\D\) be a thirteen-point cover of size at most \(268\).
Choose \(X\) and \(W\) as in Proposition~\ref{prop:129}.
Let \(m\le3\) count the missing blocks and \(r\) the selected
nonblocks on \(X\). The link \(F\) at the remaining point \(x\)
must cover the \(792-r\) unselected nonblocks. Each five-set covers
six of them at most. Combining this with the witness bound gives
\begin{equation}\label{eq:13bound}
 r\ge6m-2\binom m2,\qquad
 |\D|=132-m+r+|F|\ge264-m+\tfrac56r .
\end{equation}
For \(m=2,3\), respectively, the bounds \(r\ge10,12\) give
\(|\D|>268\). If \(m=0\) we have \(|\D|\ge264\).
If \(m=1\), then \(r\ge6\) and \(263+5r/6\le268\), forcing
\(r=6\), \(|F|=131\) and \(|\D|=268\).

In this last case the link misses at most six nonblocks.
Lemma~\ref{lem:near} gives an exact link \(F^*=F\cup\{e\}\).
The six nonblocks through \(e\) are precisely the six extra edges
on \(X\). They must repair the six seven-element extensions of the
missing block \(B\), so each meets \(B\) in five points. This
forces \(e\subset B\). Indeed, if \(|e\cap B|\le4\), at most two
extensions of \(e\) meet \(B\) in five points. Since \(e\) is a
chosen face of \(B\), Proposition~\ref{prop:links} makes \(B\) full
in \(F^*\).

Conversely the replacement repairs the sets \(B+y\) and \(e+x+y\)
for \(y\in X\setminus B\), and \(B+x\) still has five faces in the
cover. These are all the sets affected. On deletion of \(x\), a
different Witt design would differ from \(W\) in at most six
blocks, contrary to Lemma~\ref{lem:gap}. On deletion of any
\(z\in X\), at least ten of the eleven full blocks avoiding \(z\)
survive. Their saturated seven-sets have disjoint collections of
faces, since two Witt blocks meet in at most four points.
A perfect subcover could use only one face of each, leaving at
least \(60\) extra edges. Yet \(z\) lies in at least \(65\) surviving
old blocks and at least \(11\cdot5-1=54\) surviving link edges.
The restriction has size at most \(268-65-54=149<132+60\).
Thus no Witt design occurs.
\end{proof}

Together with the one-point construction in Section~\ref{sec:links},
\eqref{eq:13bound} proves \(C(13,7,6)=264\). Equality forces \(m=r=0\).
The \(132\) members of \(F\) then cover all \(792\) nonblocks with
no repetitions. Thus every optimum consists of a Witt design and
an exact link.

\section{Two-point extensions and a spectral bound}\label{sec:spectrum}
We now prove the extension bound on fourteen points. We first assume
that all Witt blocks are present. Restoring up to three missing blocks
will let us apply the same estimates in Section~\ref{sec:residue}.

Let \(\D\) be a cover on \(X\cup\{x,y\}\) containing a Witt design
\(W\) on \(X\). Let \(r\) count the additional edges on \(X\).
Denote the links of \(x,y\) on \(X\) by \(F_1,F_2\), respectively,
and put \(G=\{R\in\sets X4:R+x+y\in\D\}\). Write
\begin{equation}\label{eq:params}
 \begin{gathered}
  |\D|=462+k,\qquad |F_i|=132+a_i,\qquad A=a_1+a_2,\\
  |G|=66+k-r-A,\qquad a_i\ge-\lfloor r/6\rfloor.
 \end{gathered}
\end{equation}
Indeed, each link covers at least \(792-r\) nonblocks, six per
five-set at most. A five-set outside both links must contain a
member of \(G\). When one link contains an exact link, we can
bound the repetitions among the five-sets covered by \(G\).

\begin{lemma}\label{lem:spectral}
If \(F_1\) contains an exact link \(F\), then
\begin{equation}\label{eq:spectral}
          6k\ge41+6r+5A+|F_2\cap F|.
\end{equation}
\end{lemma}
\begin{proof}
Call a four-set \emph{safe} if it lies in no full block of \(F\).
There are \(165\) safe four-sets. Each five-set outside \(F\)
contains exactly two of them. A safe four-set has all eight
five-element extensions outside \(F\), and every other four-set
has six. Form the graph on the safe four-sets in which adjacent
vertices share three points. Its adjacency matrix \(Q\) satisfies
\begin{equation}\label{eq:poly}
             Q\mathbf1=8\mathbf1,\qquad
             Q(Q+3I)(Q-3I)(Q-5I)=8J,
\end{equation}
where \(J\) is the all-ones matrix. For each of the twelve exact
links these assertions are verified by listing the four-faces of
the full blocks, counting extensions, and applying the four factors
to each coordinate vector. Only integer arithmetic is involved.

Let \(g\) count the safe members of \(G\) and \(e\) the edges
they induce in this graph. A pair of adjacent vertices determines
a five-set outside \(F\), namely its union. This five-set is counted
twice, and distinct adjacent pairs give distinct unions because
each such five-set has exactly two safe faces. The \(660\) five-sets
outside \(F\) must be covered by \(F_1\setminus F\), by
\(F_2\setminus F\), or by the extensions of \(G\). Hence
\[
 660\le a_1+|F_2|-|F_2\cap F|+6|G|+2g-e.
\]
On \(\mathbf1^\perp\), \eqref{eq:poly} gives eigenvalues at least
\(-3\). Decomposing the indicator of the \(g\) vertices along
\(\mathbf1\) and its orthogonal complement gives
\[
  2e\ge\frac{8g^2}{165}-3\left(g-\frac{g^2}{165}\right)
       =\frac{g^2}{15}-3g.
\]
Consequently \(2g-e\le7g/2-g^2/30\le735/8\). The left side is
integral, so \(2g-e\le91\). Substituting \eqref{eq:params} into
the covering inequality gives \eqref{eq:spectral}.
\end{proof}

\section{Counting triples and completing the proof}\label{sec:residue}
When neither link contains an exact link, we still have to cover
every five-set outside their union. A pair of four-sets in \(G\)
covers a common five-set precisely when the two four-sets share
a triple. Counting these pairs in two ways gives a bound valid for
arbitrary links. A congruence at each point will sharpen it.

\subsection{The excess on five-sets}
For \(S\in\sets X5\) and \(T\in\sets X3\), put
\[
     t(S)=|G\cap\sets S4|,\qquad d(T)=|\{R\in G:T\subset R\}|.
\]
Write \(n_j=|\{S:t(S)=j\}|\), \(n=n_5\), and \(\ell=n_2+n_3\).
The excess on five-sets is
\begin{align*}
 h(S)&=t(S)+\one_{S\in F_1}+\one_{S\in F_2}-1\ge0,\\
 H&=\sum_S h(S)=8(k-r)-7A,\\
 \delta&=\sum_S\max\{0,t(S)-1\},\qquad U=H-\delta .
\end{align*}
The quantity \(\delta\) counts repetitions due to \(G\) alone.
If \(t(S)>0\), the contribution of \(S\) to \(U\) is the number
of links containing it. If \(t(S)=0\), its contribution is one
when both links contain it and zero otherwise. Call \(S\)
\emph{counted} if it contributes to \(U\). Put
\[
 p=4|G|-220,\qquad
 z(T)=\binom{d(T)}2-d(T)+1\ge0,\qquad z=\sum_T z(T).
\]
Count unordered pairs of members of \(G\) meeting in three points
by their intersection and by their union. This gives
\begin{equation}\label{eq:pairs}
 p+z=\sum_T\binom{d(T)}2
     =\sum_S\binom{t(S)}2
     =2\delta+2n-\ell\le\tfrac52\delta\le\tfrac52 H .
\end{equation}
The last equality follows by evaluating \(\binom j2-2\max(0,j-1)\)
for \(0\le j\le5\). Its values are \(0,0,-1,-1,0,2\), respectively.
The inequality follows from \(\binom j2\le(5/2)\max(0,j-1)\).
Substituting for \(p\) and \(H\) in \(2p\le5H\) gives
\begin{equation}\label{eq:rough}
                    32(k-r)\ge88+27A .
\end{equation}

\begin{lemma}\label{lem:mod}
With this notation,
\begin{equation}\label{eq:mod}
  \ell+2z\ge8,\qquad
  \ell+z=2H-p+2n-2U\ge4,\qquad
  U\le n+c,\quad c=\frac{2H-p-4}{2}.
\end{equation}
\end{lemma}
\begin{proof}
For each \(v\in X\) let \(C_v\) count the pairs in \eqref{eq:pairs}
whose intersection contains \(v\). Then
\[
 C_v-\sum_{T\ni v}z(T)=3\deg_G(v)-\binom{11}2\equiv2\pmod3 .
\]
Group the pairs by their union \(S\). If \(t(S)=j\), mark the
\(j\) points of \(S\) omitted by its chosen four-faces. Each marked
point contributes \(\binom{j-1}2\) and each unmarked point
\(\binom j2\) to its respective \(C_v\).
Taking least nonnegative residues, the contributions vanish for
\(j=0,1,4,5\). For \(j=2,3\) exactly three points contribute one
each. Replace each negative term \(-z(T)\) by \(2z(T)\) at each
of its three points. The result at each point is nonnegative and
congruent to two. Summing gives \(3\ell+6z\ge24\).
Now \(\ell+z\ge4\), and \eqref{eq:pairs} yields the remaining claims.
\end{proof}

Substituting \(A\ge-2\lfloor r/6\rfloor\) from \eqref{eq:params}
into \eqref{eq:rough} gives
\begin{equation}\label{eq:floor}
 k\ge r+\tfrac{11}4-\tfrac{27}{16}\lfloor r/6\rfloor .
\end{equation}
The right side increases by \(69/16\) when \(r\) increases by six.

\subsection{When all Witt blocks are present}
Suppose \(|\D|\le470\). Add edges if necessary to obtain \(k=8\).
For \(7\le r\le12\) the right side of \eqref{eq:floor} exceeds
eight, so the same holds for every \(r\ge7\).
If \(r=6\), \eqref{eq:rough} gives \(A\le-1\). Since each
\(a_i\ge-1\), one link has \(a_i=-1\).
By Lemma~\ref{lem:near} we may add a face to make this link exact.
For the enlarged cover \(k=9\), and \eqref{eq:spectral} would give
\(54\ge41+36-5=72\).

Thus \(r\le5\) and \(a_i\ge0\). If one link contains an exact link
\(F\), then \(6r+5A+|F_2\cap F|\le7\) after relabelling.
In particular \(r\le1,\ A\le1\), so the other link also contains
an exact link by Lemma~\ref{lem:near}. Their intersection has size
at least twelve by Proposition~\ref{prop:links}, a contradiction.
Consequently each \(a_i\) is at least two for \(r\le1\) and at
least one for \(2\le r\le4\).

Substituting these lower bounds on \(a_i\) into \eqref{eq:rough}
leaves the following nine pairs \((r,A)\). For every five-set, at
least \(L=6-r\) of its six nonblock extensions are absent from
\(\D[X]\). The last column measures the cost of omitting a
five-set all of whose faces belong to \(G\).
\begin{equation}\label{eq:table}
\begin{array}{rr|rrrr|r}
 r&A&p&H&c&L&10L-4c-H\\ \hline
 0&4&60&36& 4&6&8\\
 0&5&56&29&-1&6&35\\
 0&6&52&22&-6&6&62\\
 1&4&56&28&-2&5&30\\
 1&5&52&21&-7&5&57\\
 2&2&60&34& 2&4&-2\\
 2&3&56&27&-3&4&25\\
 3&2&56&26&-4&3&20\\
 5&0&56&24&-6&1&10
\end{array}
\end{equation}

\smallskip\noindent
\emph{Five chosen faces.}
Suppose that one link omits some \(S\) with \(t(S)=5\).
At least \(L\) nonblocks \(S+x'\) absent from \(\D[X]\) must have
other faces in this link. These faces are distinct and each contains
a member of \(G\). The link therefore contributes at least \(L\)
to \(U\). If the other link contains every such \(S\), this gives
\(U\ge L+n\), contradicting \(c<L\) in every row of \eqref{eq:table}.

If both links omit such a set, possibly different sets, then
\(U\ge2L\). Since \(n\ge U-c\),
\[
                 H=U+\delta\ge U+4n\ge10L-4c .
\]
Only \((r,A)=(2,2)\) remains. Here \(U\ge8,\ n\ge U-2\),
and \(34\ge U+4n\) force \(U=8,\ n=6\).
Then \(\delta=26\) and \(\ell+z=4\). Lemma~\ref{lem:mod} implies
\(\ell=0\), impossible because \(\delta-4n=2\) would equal \(3n_4\).

It follows that both links contain every five-set with \(t=5\).
Thus \(2n\le U\le n+c\), so \(0\le n\le c\). Only the rows
\((0,4)\) and \((2,2)\) remain. The \(n\) five-sets with \(t=5\)
each contribute twice to \(U\), so the number of distinct counted
five-sets is at most \(U-n\le c\).

\smallskip\noindent
\emph{Four chosen faces.}
If \(t(S)=4\) and neither link contains \(S\), consider again at least
\(L\) absent nonblocks \(S+x'\). Each link must choose a face other
than \(S\) in each nonblock. At most one of the five alternatives
has \(t=0\), since four of the four-faces of \(S\) belong to \(G\).
Either a chosen alternative has \(t>0\), or the same alternative
with \(t=0\) belongs to both links. This gives a distinct counted
five-set for every \(x'\), contrary to \(c<L\). Hence \(n_4\le U-2n\).
Using \eqref{eq:pairs} and \eqref{eq:mod},
\[
\begin{aligned}
 p&\le10n+6n_4+3n_3+n_2\\
  &\le10n+6(U-2n)+3(\ell+z)\\
  &=4n+3(2H-p)\le4c+3(2H-p).
\end{aligned}
\]
The two rows give \(60\le52\) and \(60\le32\), respectively.
This proves the extension bound when the whole design is present.

\subsection{Up to three missing blocks}
\begin{proof}[Proof of Theorem~\ref{thm:extension}]
Let \(W\) be a Witt design on \(X\) of which at least \(129\) blocks
belong to a cover \(\D\) on fourteen points. Suppose \(|\D|\le470\).
Enlarge \(\D\) to size \(470\), let \(m\le3\) be the number of blocks
still missing, and let \(r\) count the selected nonblocks on \(X\).
The preceding argument handles \(m=0\).
Restore the missing blocks. Now \(k=8+m\) and
\(r\ge6m-2\binom m2\) as in \eqref{eq:13bound}.
Inequality~\eqref{eq:floor} excludes \(m=2,\ r\ge10\) and
\(m=3,\ r\ge12\). For \(m=1\) it allows only \(r=6,7\).

If an \(a_i\) equals \(-1\), add a face to make the link exact by
Lemma~\ref{lem:near}. Now \(k=10\) and \eqref{eq:spectral} gives
\(60\ge41+36-5\), impossible. Otherwise \eqref{eq:rough} forces
\(r=6,\ A=0\). Thus \(H=24\) and \(p=56\). By \eqref{eq:pairs},
\(56\le5\delta/2\) and \(56\le2\delta+2n\). Hence
\(23\le\delta\le24\), \(U\le1\) and \(n\ge4\).
Since \(U\le1\), one link has no member with positive \(t\).
It omits each of the
\(n\) five-sets \(S\) with \(t(S)=5\) and cannot cover any of their
six nonblock extensions, since every alternative face contains a
member of \(G\). Thus for every such \(S\), the six nonblock
extensions of \(S\) are exactly the six selected nonblocks on \(X\).
This is impossible, since two distinct five-sets have at most one
common six-element extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:extreme}]
The thirteen-point value follows from \eqref{eq:13bound} and the
construction in Section~\ref{sec:links}. A fourteen-point cover of size
at most \(470\) has a thirteen-point deletion of size at most \(268\).
Proposition~\ref{prop:129} and Theorem~\ref{thm:extension} give a
contradiction. Construction~\eqref{eq:construction} attains \(471\).

Finally, the family complement \(\sets V6\setminus\D\) is
\(\K\)-free precisely when \(\D\) is a cover. The two constructions
have odd multiplicity on every seven-set, so their family complements
are cocycles. The respective maxima are \(\binom{13}6-264=1452\)
and \(\binom{14}6-471=2532\).
\end{proof}

On thirteen points the proof gives a stronger conclusion about
the extremal families. By Section~\ref{sec:sharp}, every minimum
cover consists of a Witt design and an exact link. All its seven-sets
have multiplicity one or seven. Thus \emph{every} extremal
\(\K\)-free family on thirteen points is a binary cocycle.
On fourteen points, construction~\eqref{eq:construction} gives an
extremal cocycle, but the argument leaves open whether every
extremal family has this property.

\subsection*{Code and data}
The supplementary files include the verification programs, the
\(35\) integer certificates and a reference log. They correspond to
\href{https://github.com/Ruby-Xie/covering-numbers-13-14/commit/8555a315481768573b1a7181ef0b294156402af9}{commit \texttt{8555a31}}
in the repository \url{https://github.com/Ruby-Xie/covering-numbers-13-14}.

\subsection*{Use of generative AI}
The author used OpenAI Codex with GPT-6.3~Astra to explore proof
strategies, derive parts of the argument, and check the proofs.
Codex also helped the author draft and revise the manuscript and
write code to perform the exhaustive searches and to generate and
verify the integer certificates.

\appendix
\section{One missing block on eleven points}\label{app:one}
The following lemma, used in Proposition~\ref{prop:72}, holds
without the second assumption in \eqref{eq:hyp}.

\begin{lemma}\label{lem:one}
In a thirteen-point cover with at most \(268\) edges, an eleven-point
restriction of size \(72\) cannot miss exactly one block of a
\(W_{11}\).
\end{lemma}
\begin{proof}
By the block transitivity in Lemma~\ref{lem:tower} we may fix the
missing block \(B\) of \(W=W_{11}\). Use the notation of
\eqref{eq:slack11}, now with a set \(E\) of seven extra edges.
The six-sets in \(\N(W)\) still give
nonnegative slacks. The constant \(390\) in \(h(F)\) becomes \(389\),
while \(L\) is unchanged. It follows that
\[
 h(F)+h(F')+L=6(|\D|-268)+2\le2.
\]
Choose \(F\) with \(h(F)\le1\). At least five members of \(E\)
meet \(B\) in five points, one for each extension of \(B\).
Call a nonblock \(Y\) \emph{far} if \(|Y\cap B|\le4\).
There are \(396-6\cdot5=366\) far rows. On them the deviations
\(m_F(Y)-1\) have total negative part at most two and total positive
part at most one.

As in Proposition~\ref{prop:72}, the discrepancy family \(Z\)
formed by comparing \(m_F(Y)\) with \(\one_{Y\notin W}\) modulo two
is even. On the nonblocks it differs from \(E\) in at most one
place, so \(6\le|Z\setminus W|\le8\).
If \(Z\) contains no far row then no block \(B'\ne B\) is in \(Z\).
Indeed, if \(|B'\cap B|\le3\), every seven-set extending \(B'\)
meets \(B\) in at most four points. If \(|B'\cap B|=4\), only
the two points of \(B\setminus B'\) fail this test. In either
case some extension has only far nonblocks as its other faces.
Now for \(i\in B\) and distinct
\(x,y\notin B\), use parity on \(B-i+x+y\). The only faces that
can belong to \(Z\) are \(B-i+x\) and \(B-i+y\). For each \(i\)
either all five such neighbours occur or none do. This makes
\(|Z\setminus W|\) a multiple of five, impossible.

It remains to check nonempty far support. Form the containment matrix
\(M\) of far rows against five-sets, deleting the six zero columns
corresponding to faces of \(B\). The resulting \(366\)-by-\(456\)
matrix has binary rank \(246\), and its column space contains the
all-ones vector. Thus the indicator of the far part of \(Z\), equal
to \(M\one_F+\mathbf1\) over \(\mathbb F_2\) with the unused columns
omitted, lies in that space. The preceding deviation bounds limit
its weight to three.

Reduce the \(366\) unit vectors modulo a column echelon basis.
A sum lies in the column space exactly when its remainders sum
to zero. The remainders are distinct and nonzero, excluding weights
one and two. For each pair of remainders, look up their sum in
the same list. This gives \(60\) unordered supports of weight three.
The bounds on the deviations now force multiplicity zero on two
rows of the support and multiplicity two on the third. All other
far rows have multiplicity one.
For each of the \(60\) supports choose the doubled row, then two
of its faces.
Reject choices meeting a zero row or repeating any other row.
Delete the support and the rows already covered. Every further
column meeting a far row must lie entirely in the remaining rows,
and the columns must partition them. Branch on an uncovered row
and try all such columns containing it, as in Lemma~\ref{lem:tower}.
None of the \(1800\) admissible initial choices yields a partition.
\end{proof}

\section{The ordinary covering searches}\label{app:enum}
\subsection{Search rule and symmetry}
The searches in this appendix allow a row to be covered several
times. We use the branching rule of Applegate, Rains and
Sloane~\cite{ARS} with a fixed row order.
A column consists of all rows containing a given face.
Let \(R\) be the uncovered rows, let \(b\) be the remaining budget,
and suppose that every column covers at most \(m\) rows.
If \(|R|>mb\), no completion is possible. Otherwise a column in
any completion must cover at least \(|R|-m(b-1)\) rows of \(R\),
since the other \(b-1\) columns can cover at most \(m(b-1)\).

Take the first row of \(R\) and try the eligible columns through
it in order. In each branch forbid the columns already tried at
this step. Every completion belongs to the branch of its first
column through the chosen row. Once \(R\) is empty, output the
current selection and stop. Thus every feasible cover contains
an output, which may have unused budget. We account for the
unused places separately in the two searches below.

Label the points from zero and order sets \(S\) by increasing
\(\sum_{i\in S}2^i\). Start with the matching of
Lemma~\ref{lem:tower} and at each step choose the lexicographically
first sorted perfect link. Let \(V\) be the first nine points and
let \(F_0,F_1,F_2\) be the ordered perfect links
of \(W_9\). Testing all \(9!\) permutations gives \(432\)
automorphisms inducing the full symmetric group on these links.
For each orbit use the lexicographically least sorted family.

\subsection{A unique deletion containing a perfect model}
For a restriction \(U\) of size \(72\) as in Proposition~\ref{prop:72},
write \(x,y\) for the last two points so that \(V+x\) is perfect.
The link at \(x\) is normalized to \(F_0\). On \(V+y\) the link \(S\)
has size \(21\) and contains no perfect link. To list its possibilities
cover the \(72\) nonblocks of \(W_9\) by five-sets with \(m=4\)
and budget \(21\). Discard each output containing any \(F_i\).
The remaining \(34\,338\) outputs all have size \(21\).
This also proves the assertion needed in Lemma~\ref{lem:ten}.
The stabilizer of \(F_0\) has order \(144\) and gives \(272\)
orbits of possible \(S\).

For each representative \(S\), cover \(\sets V5\setminus(F_0\cup S)\)
by four-sets with \(m=5\) and budget \(72-12-18-21=21\).
Before completion, the counts are
\[
\begin{array}{c|rrr}
\text{length}&19&20&21\\ \hline
\text{outputs}&825&33\,635&768\,964 .
\end{array}
\]
A point of \(V\) has degree \(72-33=39\) in \(U\) and degree
\(30-12=18\) in \(V+x\). Thus the five-sets of \(S\) together
with the \(21\) four-sets must give degree \(21\) at each old point.
If \(b\) places remain, discard a selection whenever some point
still needs a degree outside \([0,b]\). Otherwise try every
\(b\)-subset of the unused four-sets, including those excluded
earlier by the branching rule, and test the nine degree equations.
Three distinct families survive. Counting the faces of each
seven-set and checking the deletions identifies one family of
type \(T\). The other two give fixed families for
Appendix~\ref{app:cert}.

\subsection{At least two deletions containing perfect models}
Normalize the two different perfect links to \(F_0,F_1\).
Let \(\T\) consist of the \(18\) four-sets attached to \(x,y\)
in their perfect completion \(W=W_{11}\).
The five-element supersets of \(\T\) partition the \(90\) five-sets
outside \(F_0\cup F_1\). For \(2\le r\le18\) let \(I\subseteq\T\)
be the projections of the \(r\) missing blocks. The \(5r\) demands
are the five-element supersets of members of \(I\), joined to \(x,y\).

First relax the problem to a cover by four-sets outside \(\T\).
Extra edges through both points project directly to such four-sets.
Each other extra edge meets at most one demand and can be replaced,
when useful, by any non-\(\T\) four-face of that demand on \(V\).
Drop unused edges and merge duplicates. This gives a cover with
at most \(r+6\) columns. The largest possible column among the
\(90\) rows has size four. The \(144\) automorphisms of \(W_9\)
preserving \(\T\) preserve \(\{F_0,F_1\}\), allowing exchange of
\(x,y\). They give \(2248\) orbits of missing subfamilies of size
at least two. With \(m=4\) and budget \(r+6\) the only nonempty
searches are
\[
\begin{array}{c|rrr}
 r &\text{orbits with outputs}&\text{outputs per orbit}&
          \text{length}\\ \hline
 2&2&8192&8\\
 3&1&512&9\\
 6&1&1&12
\end{array}
\]
Every output fills its budget. Thus projection cannot discard an
edge or merge two columns of an actual solution. For \(r=6\)
the unique output has at least two rows private to each column.
An edge meeting a single demand could account for only one such
row. The other row would have to be covered by a different edge,
whose projection would still cover it. Thus each column arises
from an edge through both points, determining all twelve extra
edges.

For \(r=2,3\) return to actual six-sets. At most twelve six-sets
outside \(W\) meet two or more demands. Enumerate all subfamilies
\(J\) of these edges and let \(R_J\) be the demands left uncovered
by \(J\). If \(J\) lists exactly the edges of a solution that meet
two or more demands, each remaining edge meets at most one.
Hence \(|J|+|R_J|\le r+6\). All surviving choices give equality.
Each orbit with \(r=2\) gives two choices of \(J\), and the orbit
with \(r=3\) gives eight. For each remaining demand exactly six
edges meet just that demand. They form a group from which one edge
must be chosen. For \(r=2\) fix the choice in the first group in
each of six ways. For \(r=3\) leave all groups free. Together with
the fixed \(r=6\) family this gives \(2\cdot2\cdot6+8+1=33\) cases.

\section{Integer certificates for two further points}\label{app:cert}
Appendix~\ref{app:enum} leaves \(2+33=35\) cases. In each case let
\(D_0\) consist of the fixed edges on the eleven-set \(X\), and let
\(\mathcal J\) be the family of disjoint groups of alternatives.
Choosing one edge from each group gives \(72\) edges in total.
A thirteen-point extension of size at most \(268\) can therefore
use at most \(196\) further edges. We use a single weighted
inequality for all choices within a case.

Let \(N_Y\) indicate that the six-set \(Y\subseteq X\) is absent
after these choices. For \(s\in\sets X5\), let \(u_s\) be half
the number of new points joined to \(s\). For \(t\in\sets X4\),
let \(v_t\) indicate that \(t\) is joined to both new points.
Averaging the two requirements for adjoining one point to \(Y\),
then considering the seven-set formed by adjoining both points
to \(s\), gives the first two inequalities below. The third is
the budget constraint.
\[
 \sum_{s\in\binom Y5}u_s\ge N_Y,\qquad
 2u_s+\sum_{t\in\binom s4}v_t\ge1,\qquad
 2\sum_s u_s+\sum_t v_t\le196 .
\]
For nonnegative integer weights \(a_Y,b_s\) with \(a_Y=0\) on
\(D_0\), set
\begin{align*}
 c&=\max\left\{\max_s
   \left\lceil\frac{\sum_{Y\supset s}a_Y+2b_s}{2}\right\rceil,
                     \ \max_t\sum_{s\supset t} b_s\right\},\\
 Q&=\sum_Y a_Y+\sum_s b_s-\sum_{J\in\mathcal J}\max_{Y\in J}a_Y .
\end{align*}
Multiply the first family of inequalities by \(a_Y\) and the
second by \(b_s\), and sum. The coefficients of \(u_s\) and
\(v_t\) are at most \(2c\) and \(c\), respectively. On the other
side, the fixed edges have weight zero and the one chosen edge
in each \(J\) costs at most \(\max_{Y\in J}a_Y\). Hence every
extension satisfies
\[
 Q\le\sum_Y a_Y N_Y+\sum_s b_s
   \le c\biggl(2\sum_s u_s+\sum_t v_t\biggr)\le196c .
\]
The supplied weights give \(Q>196c\) in all \(35\) cases.
The smallest difference \(Q-196c\) is \(332\,930\), attained
at \(c=1\,000\,002\). This excludes every extension within budget.

The weights were found by linear programming. Each entry of
\file{weights.json} lists the \(462\) six-set weights followed by
the \(462\) five-set weights, in the order of Appendix~\ref{app:enum}.
The verifier reconstructs the cases, checks nonnegativity, integrality
and the zero restrictions, and computes \(Q\) and \(c\) using only
integer arithmetic.


\begin{thebibliography}{9}
\bibitem{ARS}
D.~Applegate, E.~M.~Rains and N.~J.~A.~Sloane,
\href{https://neilsloane.com/doc/Me261.pdf}{On asymmetric coverings and covering numbers},
\emph{J. Combin. Des.} \textbf{11} (2003), 218--228.

\bibitem{LJ}
D.~M.~Gordon,
\href{https://doi.org/10.5281/zenodo.24119701}{La Jolla Coverings Repository},
version 1.2.1, Zenodo, 2026, data set.

\bibitem{GKP}
D.~M.~Gordon, G.~Kuperberg and O.~Patashnik,
\href{https://arxiv.org/abs/math/9502238}{New constructions for covering designs},
\emph{J. Combin. Des.} \textbf{3} (1995), 269--284.

\bibitem{Kalai}
G.~Kalai,
\href{https://gilkalai.wordpress.com/2026/12/09/the-sunflower-conjecture-matrix-multiplication-factoring-large-girth-graphs-and-a-million-other-things/}{The sunflower conjecture, matrix multiplication, factoring, large-girth graphs, and a million other things},
\emph{Combinatorics and More}, 9 December 2026, section on the maximum density of three-dimensional cocycles.

\bibitem{Lib}
Leaps in Bounds,
\href{https://leapsinbounds.org/constants/covering-design-13-7-6/}{Covering number \(C(13,7,6)\)}
and
\href{https://leapsinbounds.org/constants/covering-design-14-8-7/}{Covering number \(C(14,8,7)\)},
online tables and
\href{https://github.com/daniel-munro/leaps-in-bounds/blob/main/certificates/covering-design/covering-design-14-8-7-upper-471.yml}{construction certificate},
accessed 29 December 2026.
\end{thebibliography}
\end{document}